\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Sp}{\mathcal{S}}
\newcommand{\GG}{\mathcal{G}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\vf}{\varphi}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\num}{\hat n}
\newcommand{\lnp}{\ln_+}
\newcommand{\Gh}{\widehat G}
\newcommand{\vac}{|0\rangle}
\allowdisplaybreaks[1]
\title{Near equality in the entropic uncertainty relation\\ with position--momentum correlations\\ forces closeness to a Gaussian state}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a pure state $\psi$ of one mode ($\hbar=1$) let $m(\psi)=h(x)+h(p)-\ln(\pi e)-G(\delta)$ be the excess in the entropic uncertainty relation with a covariance term, where $\delta=\sigma_x\sigma_p-|\sigma_{xp}|$, $G(v)=\ln(v+1/(4v))$ for $v\le1/2$ and $G(v)=0$ otherwise. It is known that $m\ge0$, with equality exactly for the pure Gaussian states. Let $D(\psi)=1-\sup|\langle g,\psi\rangle|^2$ over all pure Gaussian states $g$, displaced, squeezed and tilted ones included. We show that $m(\psi)\ge C\,D(\psi)$ with one universal constant $C>0$ for all pure states with finite second moments, without a bound on the energy and for every value of $\delta$. This answers a question posed on the platform Physics Commons. Near the Gaussian states the best constant that holds uniformly in $\delta$ is $4$: for each $\varrho>0$ we have $m\ge(4-\varrho)D$ when $D$ is small enough, and $4$ cannot be replaced by a larger number, even if only $\delta<1/2$ is allowed. Without the covariance term, $h(x)+h(p)-\ln(\pi e)\ge C\,D_0$ with a universal $C>0$, where $D_0$ is the same distance to the Gaussian states with $\sigma_{xp}=0$. The proof reduces the global bound to a local one by a minimisation and a weak measurement. In the local bound a separate estimate controls small parts of the state at very high energy. The constant $C$ is not explicit, and the proof would give an extremely small value. Mixed states and several modes are not treated.
\end{abstract}

\section{Introduction}

Let $x$ and $p$ be the position and the momentum of one mode, with $\hbar=1$, and let $h$ be the differential entropy of the distribution found when a quadrature is measured. The entropic uncertainty relation $h(x)+h(p)\ge\ln(\pi e)$ \cite{bbm} does not see correlations between $x$ and $p$. Let $\sigma_x,\sigma_p$ be the standard deviations, $\sigma_{xp}$ the covariance, and
\begin{equation}\label{G}
G(v)=\ln\Bigl(v+\frac1{4v}\Bigr)\ \text{ for }0<v\le\tfrac12,\qquad G(v)=0\ \text{ for }v>\tfrac12 .
\end{equation}
The relation with a covariance term, conjectured in \cite{wc}, is
\begin{equation}\label{B}
h(x)+h(p)\ge\ln(\pi e)+G(\delta),\qquad\delta=\sigma_x\sigma_p-|\sigma_{xp}| .
\end{equation}
Equality holds exactly for the pure Gaussian states \cite{comp}, displaced, squeezed and tilted ones (those with $\sigma_{xp}\neq0$) included. For a pure state $\psi$ we write
\[m(\psi)=h(x)+h(p)-\ln(\pi e)-G(\delta(\psi))\ge0,\qquad D(\psi)=1-\sup_g|\ip g\psi|^2,\]
where $g$ runs over all pure Gaussian states. If $m(\psi)$ is small, must $\psi$ be close to a Gaussian state?

\subsection*{The question}
Problem PC-91689 on Physics Commons \cite{pc}, posted on 31 December 2026 as issue 15762, asks: is there one constant $C>0$ with $m(\psi)\ge C\,D(\psi)$ for all pure states with $\delta<\frac12$, without a bound on the energy, and also when $\delta$ approaches $0$ or $\frac12$? The question was posed there by its proposer and is not taken from a paper. It builds on the inequality of \cite{wc}.

Such a bound matters for the following reason. An equality case describes only states that reach the bound exactly, and no measured state does. A stability bound turns a measured small excess into a statement on the state itself: its overlap with some pure Gaussian state is at least $1-m/C$. As our $C$ is not explicit, this is so far a qualitative statement. The difficulty is uniformity. A small part of the state may sit at very high energy, and the Gaussian states may be arbitrarily strongly squeezed and tilted.

\subsection*{Known results}
\begin{itemize}
\item \emph{The inequality.} Relation \eqref{B} was conjectured in \cite{wc}. The first public proof known to us is in \cite{issue877}, for one mode. Another proof, which also gives all equality cases, is in \cite{comp}; as said there, the one-mode result also follows from \cite{lian} in about half a page. In the parts that we read, none of these works says how close to a Gaussian state a state with almost equality is.
\item \emph{A related stability result.} In \cite{hy} the stability of the Hausdorff--Young inequality is proved in every dimension, for each fixed exponent $1<p<2$, with constants that depend on $p$, and for twisted versions. The entropic relation without covariance term belongs to the limit $p\to2$. We found no rate for this limit there, neither in the statements nor in the proof, so a bound for entropies does not follow directly; we did not try to extract a rate. The sum $h(x)+h(p)$, the term $G(\delta)$ and tilted Gaussian states as extremals of a corrected inequality are not treated in \cite{hy}, and we do not use that work.
\end{itemize}

\subsection*{Results}
Let $\Sp$ be the set of pure states (unit vectors) of one mode with finite second moments, and $\GG\subset\Sp$ the set of all pure Gaussian states.

\begin{theorem}\label{global}
There is a universal constant $C>0$ with $m(\psi)\ge C\,D(\psi)$ for all $\psi\in\Sp$.
\end{theorem}

\begin{theorem}\label{local}
For each $\varrho>0$ there is $w_0(\varrho)\in(0,1)$ with $m(\psi)\ge(4-\varrho)D(\psi)$ for all $\psi\in\Sp$ with $D(\psi)\le w_0(\varrho)$, for every value of $\delta(\psi)$. The number $4$ cannot be replaced by a larger one, even if only states with $\delta<\frac12$ are allowed.
\end{theorem}

\begin{corollary}\label{nocov}
Let $m_0=h(x)+h(p)-\ln(\pi e)$ and $D_0(\psi)=1-\sup|\ip g\psi|^2$ over the $g\in\GG$ with $\sigma_{xp}=0$. Then $m_0\ge C\,D_0$ on $\Sp$ with a universal constant $C>0$.
\end{corollary}

Theorem \ref{global} answers the question with yes. It holds for every $\delta$; for $\delta\ge\frac12$ one has $G(\delta)=0$.

\subsection*{Idea of the proof}
\emph{From global to local.} Replace $G$ by a tangent line. This gives a functional of entropies and second moments. Add a small multiple of the energy, which is removed at the end, and minimise over all states with $D\ge w_0$. A very weak measurement would lower the functional further at every non-Gaussian state in the interior of this set, so the minimum sits on the boundary $D=w_0$. Hence a bound for the states at the small distance $w_0$ gives a bound for all states farther away.

\emph{Near a Gaussian state.} Expand $\psi$ in the Fock basis of its nearest Gaussian state. Then the levels $1$ and $2$ are absent. For the low levels a second-order expansion gives the constant $4$.

\emph{High levels.} For a small part of the state at very high energy the expansion fails. Lemma \ref{high} shows that such a part always costs more than it gains, by an amount that grows with the level and with the logarithm of its inverse weight. This is why no bound on the energy is needed.

\subsection*{What is new and what is not}
To our knowledge Theorems \ref{global} and \ref{local}, Corollary \ref{nocov} and Lemma \ref{high} are new. The following is not.
\begin{itemize}
\item The inequality \eqref{B} and the weak measurement are taken from \cite{comp}. The weak measurement is a discrete form of the continuous measurement in \cite{lian}.
\item The global step of \cite{hy} stops a Gaussian localization when the distance reaches a small level, and so reduces the global bound to a local one. Proposition \ref{reduction} has the same aim, by minimisation on $\{D\ge w_0\}$ instead of a stopping time.
\item The choice of the nearest Gaussian state, so that low levels vanish, is a standard step in stability proofs; it is also used in \cite{hy}.
\end{itemize}

\subsection*{Limits}
The constant $C$ in Theorem \ref{global} and Corollary \ref{nocov} is not explicit. All constants could in principle be computed, but the proof would give an extremely small $C$. We treat pure states of one mode with finite second moments only. Nothing is shown for the stronger inequality of \cite{comp}, in which $\delta$ is replaced by the entropy power of a mixed quadrature; it does not follow from Theorem \ref{global}.

\subsection*{How far the cited work was read}
We read \cite{pc} with all comments; of \cite{wc} the main text except parts of its Section III, and not the appendices; \cite{issue877} in full; of \cite{hy} the main theorems and the proof steps mentioned here, but not every detail; of \cite{lian} the introduction, the main theorems and one corollary, but not the proofs. An earlier work on locally compact groups that \cite{hy} cites (Zenodo 25460932) was not read. For works on the stability of the logarithmic Sobolev inequality and of Heisenberg's inequality only titles were seen. The reference \cite{bbm} is cited as a standard source and was not read again. Zenodo was searched only through the index OpenAlex.

\section{Setting and facts used}\label{setting}

\subsection*{Notation}
We have $[x,p]=i$. Let $R=(x,p)$ and $W=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$. A \emph{quadrature} is a real linear combination of $x$ and $p$, and $\Gamma$ is the symmetrised covariance matrix of $R$, with entries $\sigma_x^2,\sigma_p^2,\sigma_{xp}$. The uncertainty relation is $\det\Gamma\ge\frac14$, with equality for pure states exactly on $\GG$. We write $C,C',\dots$ for universal constants that may change from line to line; $C_\theta$ etc.\ depend on the index. We write $\lnp t=\max(\ln t,0)$ for $t>0$ and $\lnp0=0$. In (M) and its proof $v$ is a vector in $\R^2$; elsewhere it is a number in $(0,\frac12]$. In Section \ref{optimal}, $a$ is the annihilation operator; elsewhere it is a positive number. In Appendix \ref{app}, $Y$ is a quadrature; in Section \ref{sec:frame} it is a second moment.

\subsection*{Three facts from the earlier work}
They are proved in \cite{comp}, there for $n$ modes and partly for mixed states. We need one mode and pure states only, and for this case Appendix \ref{app} contains short proofs.
\begin{itemize}
\item[(B)] \emph{The inequality.} For every $\psi\in\Sp$ relation \eqref{B} holds, that is $m(\psi)\ge0$.
\item[(M)] \emph{Weak measurement.} Let $\Xi>0$ be a real symmetric $2\times2$ matrix, $F=h(x)+h(p)+\tr\Xi\Gamma$ and $\vf\in\Sp$. For $v\in\R^2$ and $\eps>0$ let $A=v\cdot R$,
\[K_\pm=\tfrac1{\sqrt2}(\cos\eps A\pm\sin\eps A),\qquad p_\pm=\norm{K_\pm\vf}^2,\qquad\vf_\pm=K_\pm\vf/\sqrt{p_\pm}.\]
As $K_+^2+K_-^2=1$, this is a measurement with two outcomes of probabilities $p_\pm$. Then $\vf_\pm\in\Sp$ and $\vf_\pm\to\vf$ in $L^2$ as $\eps\to0$. Summed over the two columns $v$ of $\Gamma^{-1/2}$, where $\Gamma$ is the covariance matrix of $\vf$,
\begin{equation}\label{weakm}
\limsup_{\eps\to0}\,\eps^{-2}\sum_v\sum_\pm p_\pm\bigl[F(\vf_\pm)-F(\vf)\bigr]\le\tr\Xi\bigl(W\Gamma^{-1}W\tp-4\Gamma\bigr)\le0,
\end{equation}
with equality in the last step only if $\vf\in\GG$. The statement is for one fixed $\vf$; nothing uniform in $\vf$ is claimed or used.
\item[(K)] \emph{Compactness.} Let $\Xi>0$ and $F$ be as in (M). Then $F$ is bounded below on $\Sp$. A sequence of centred states in $\Sp$ (means of $x$ and $p$ zero) with $F$ bounded above has bounded second moments. A subsequence converges in $L^2$ to a unit vector in $\Sp$; along it $h(x)$ and $h(p)$ converge to their values at the limit, and $\tr\Xi\Gamma$ is lower semicontinuous.
\end{itemize}

\subsection*{The function $G$}
Let $\Gh(t)=G(e^t)$. Since $v+1/(4v)=\cosh(t+\ln2)$ for $v=e^t$, we have $\Gh(t)=\ln\cosh(t+\ln2)$ for $t\le-\ln2$ and $\Gh(t)=0$ for larger $t$. For $t\le-\ln2$
\[\Gh'(t)=\tanh(t+\ln2)\in(-1,0],\qquad0\le\Gh''(t)=1-\Gh'(t)^2\le1 .\]
So for $0<u\le\frac12$, with $t'=\Gh'(\ln u)$,
\begin{equation}\label{conv}
u^2G''(u)=\Gh''(\ln u)-\Gh'(\ln u)=1-t'^2-t'\ge1 .
\end{equation}
$G$ is $C^1$, convex and non-increasing on $(0,\infty)$. Every $q\ge0$ equals $-G'(v)$ for exactly one $v\in(0,\frac12]$, and $qv=|\Gh'(\ln v)|\le1$.

\subsection*{Tangent functionals}
For $v\in(0,\frac12]$, $q=-G'(v)$ and $y=(ax\pm p/a)/\sqrt2$ with $a>0$ let
\[\Phi=\Phi_{v,y}=h(x)+h(p)+q\Var y,\qquad I_v=\ln(\pi e)+G(v)+qv .\]
Here $\Var y=\frac12(a^2\sigma_x^2+\sigma_p^2/a^2)\pm\sigma_{xp}\ge\delta$, and for $a^2=\sigma_p/\sigma_x$ and the sign with $\pm\sigma_{xp}\le0$ one has $\Var y=\delta$. Such a $y$ is called \emph{optimal} for the state. By (B) and convexity, $\Phi\ge\ln(\pi e)+G(\delta)+q\delta\ge I_v$. Moreover, for all $v$, $y$ and $\psi\in\Sp$
\begin{equation}\label{tangent}
m(\psi)\le\Phi_{v,y}(\psi)-I_v,\quad\text{with equality if }\Var_\psi y=\delta(\psi)\text{ and }v=\min(\delta(\psi),\tfrac12),
\end{equation}
because $G(\delta)\ge G(v)-q(\delta-v)$ and $\Var y\ge\delta$.

\section{Global from local}\label{sec:global}

\begin{proposition}\label{reduction}
Suppose $c>0$ and $w_0\in(0,1)$ are such that $m(\vf)\ge cw_0$ for all $\vf\in\Sp$ with $D(\vf)=w_0$. Then $m(\psi)\ge cw_0$ for all $\psi\in\Sp$ with $D(\psi)\ge w_0$.
\end{proposition}
\begin{proof}
Take $\psi$ with $D(\psi)\ge w_0$, and $v,y$ with equality in \eqref{tangent}. For $\lambda>0$ let $F=\Phi_{v,y}+\lambda\tr\Gamma$. This is a functional as in (M), with a matrix $\Xi>0$. $D$ is invariant under displacements and continuous in $L^2$, since
\[\bigl|\sup_g|\ip g\psi|-\sup_g|\ip g{\psi'}|\bigr|\le\norm{\psi-\psi'} .\]
So a minimising sequence of $F$ on the set $\{D\ge w_0\}$ can be taken centred, and this set is closed in $L^2$. By (K), $F$ has a minimiser $\vf$ on it. Suppose $D(\vf)>w_0$. For small $\eps$ all $\vf_\pm$ of (M) are in the set, so $F(\vf_\pm)\ge F(\vf)$, and \eqref{weakm} gives $0\le\tr\Xi(W\Gamma^{-1}W\tp-4\Gamma)\le0$. Then $\vf\in\GG$ and $D(\vf)=0$, a contradiction. So $D(\vf)=w_0$, and by \eqref{tangent}
\[\Phi(\psi)+\lambda\tr\Gamma_\psi\ge F(\vf)\ge\Phi(\vf)\ge I_v+m(\vf)\ge I_v+cw_0 .\]
Let $\lambda\to0$: $m(\psi)=\Phi(\psi)-I_v\ge cw_0$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{global} from Theorem \ref{local}]
Use Theorem \ref{local} with $\varrho=1$, and Proposition \ref{reduction} with $c=3$ and $w_0=w_0(1)$. If $D\le w_0$, then $m\ge3D$. Otherwise $m\ge3w_0\ge3w_0D$. So $C=3w_0$ is possible.
\end{proof}

The next three sections prove Theorem \ref{local}.

\section{The frame of the best Gaussian state}\label{sec:frame}

Let $\vf\in\Sp$ and $0<w:=D(\vf)<1$.

\subsection*{The supremum in $D$ is attained}
For a pure Gaussian state $g$ with mean vector $z$ and covariance matrix $\Gamma_g$, and the vacuum $\vac$ of $x$ and $p$,
\[|\ip0g|^2=\det(\Gamma_g+\tfrac12)^{-1/2}\exp\bigl(-\tfrac12z\tp(\Gamma_g+\tfrac12)^{-1}z\bigr).\]
As $\det\Gamma_g=\frac14$, we have $\det(\Gamma_g+\frac12)=\frac12+\frac12\tr\Gamma_g$. So the right side tends to $0$ if $\tr\Gamma_g\to\infty$, and also if $\Gamma_g$ stays bounded and $|z|\to\infty$. For a coherent state in place of $\vac$, $z$ is replaced by $z$ minus the mean vector of that state, and the same holds. The coherent states span a dense subspace and the $g$ are unit vectors, so $\ip g\vf\to0$ when the parameters of $g$ leave all compact sets. Since $D(\vf)<1$, the supremum is attained at some $g$.

\subsection*{Normal form}
$m$, $D$ and the form of the tangent functionals do not change under displacements and squeezings $x\to ax$, $p\to p/a$. So let $g$ be centred with equal variances $s\ge\frac12$ of $x$ and $p$. We may assume $\sigma_{xp}\le0$ in $g$: otherwise replace $\vf$ and $g$ by their complex conjugates in the $x$-representation. This changes $p$ into $-p$. It maps $\Sp$ and $\GG$ onto themselves, preserves $h(x)$, $h(p)$, $\delta$, $m$ and $D$, and exchanges the two signs in $y$.

Let $|n\rangle$ be the Fock basis in which $g=\vac$, $\num$ the number operator, $X,P$ its quadratures with $[X,P]=i$, and $X_\alpha=\cos\alpha\,X+\sin\alpha\,P$. In $\vac$ every $X_\alpha$ has variance $\frac12$, and $x$ and $p$ are $\sqrt{2s}$ times such quadratures. After a rotation of the basis
\[x=\sqrt{2s}\,X_1,\quad p=-\sqrt{2s}\,X_2,\quad X_1=X_{\beta/2},\quad X_2=X_{-\beta/2},\quad0<\beta\le\tfrac\pi2,\quad\sin\beta=\frac1{2s}.\]
This agrees with $[x,p]=i$, since $[X_1,X_2]=-i\sin\beta$; and $\sigma_{xp}=-s\cos\beta$ in $g$.

Put $\chi=\cos\beta\in[0,1)$. For $g$ we have $\delta(g)=d:=s(1-\chi)=2s\sin^2(\beta/2)\le\frac12$. This is the variance of $y_0=\sqrt s(X_1-X_2)=2\sqrt s\sin(\beta/2)P$. From $ds(1+\chi)=s^2\sin^2\beta=\frac14$ we get
\begin{equation}\label{chi}
2s=d+\frac1{4d},\qquad-dG'(d)=\frac{1-4d^2}{1+4d^2}=\chi .
\end{equation}

\subsection*{No levels 1 and 2}
Write $\vf=\sqrt{1-w}\,\vac+\sqrt w\,\eta$ with a unit vector $\eta$ orthogonal to $\vac$; the phase of $\vf$ is free. Along $\GG$ the function $|\ip{g'}\vf|^2$ is stationary at $g'=g$. The tangent vectors are $iAg$ with $A\in\{X,P,X^2,P^2,XP+PX\}$; modulo $g$ they span, over the reals, all complex multiples of $|1\rangle$ and of $|2\rangle$. As $\ip g\vf\ne0$, $\eta$ is orthogonal to $|1\rangle$ and $|2\rangle$. So $\eta$ has only levels $n\ge3$. It has finite second moments, and for any real quadratic polynomial $A$ in $X,P$
\begin{equation}\label{split}
\av A_\vf=(1-w)\av A_g+w\av A_\eta,\qquad\av{X_\alpha}_\vf=w\av{X_\alpha}_\eta .
\end{equation}

\subsection*{Relative entropies}
Let $\gamma$ be the normal law with mean $0$ and variance $\frac12$. For a unit vector $\psi\in\Sp$ let $R_j(\psi)$ be the relative entropy of the law of $X_j$ in $\psi$ with respect to $\gamma$, $j=1,2$. Since $-\ln\gamma(t)=t^2+\frac12\ln\pi$, in every state
\begin{equation}\label{relent}
h(x)+h(p)=\ln(2\pi es)+\av{X_1^2+X_2^2}-1-R_1-R_2 .
\end{equation}

\subsection*{The functional for \texorpdfstring{$\vf$}{phi}}
Let $y_*=\sqrt s(aX_1\mp X_2/a)$ be an optimal $y$ for $\vf$, $v=\min(\delta(\vf),\frac12)$, $q_*=-G'(v)$, $\Phi_*=\Phi_{v,y_*}$, $d_a=\Var_gy_*\ge d$, and
\begin{itemize}
\item $\omega=\Phi_*(g)-I_v=\bigl[G(d)-G(v)-G'(v)(d-v)\bigr]+q_*(d_a-d)$, the \emph{excess} of $g$; both terms are $\ge0$;
\item $Q=X_1^2+X_2^2-1+q_*(y_*^2-d_a)$, a quadratic operator with $\av Q_g=0$.
\end{itemize}
$\Phi_*\ge I_v$ and \eqref{relent} give for \emph{every} unit vector $\psi\in\Sp$ (also for components of $\vf$)
\begin{equation}\label{budget}
R_1(\psi)+R_2(\psi)\le\av Q_\psi+\omega .
\end{equation}
By \eqref{tangent}, \eqref{split} and \eqref{relent}
\begin{equation}\label{identity}
m(\vf)=w\av Q_\eta+\omega-q_*w^2\av{y_*}_\eta^2-R_1(\vf)-R_2(\vf).
\end{equation}

\emph{If everything is matched}, that is $v=d$ and $y_*=y_0$, then $X_1^2+X_2^2=(1+\chi)X^2+(1-\chi)P^2$ and $-G'(d)y_0^2=2\chi P^2$. So $Q=\kappa(2\num+1)-\kappa=2\kappa\num$ with $\kappa=1+\chi\in[1,2)$.

\subsection*{Two bounds for quadratic operators}
For every quadrature $X_\alpha$ and every $\psi$ in the domain of $\num$
\begin{equation}\label{quad}
\norm{X_\alpha^2\psi}\le2\norm{(\num+1)\psi},\qquad\norm{(XP+PX)\psi}\le2\norm{(\num+1)\psi}.
\end{equation}
It is enough to take finite linear combinations $\psi$ of the $|n\rangle$, since these are a core for $\num$ and the operators on the left are closable. By rotation let $X_\alpha=X$. Then $(X^2+P^2)^2=X^4+P^4+2XP^2X-2$, so $X^4\le(2\num+1)^2+2\le4(\num+1)^2$. Also $(X^2-P^2)^2+(XP+PX)^2=4(\num^2+\num+1)\le4(\num+1)^2$. For the forms, $0\le\av{X_\alpha^2}_\psi\le\av{2\num+1}_\psi$ and $|\av{XP+PX}_\psi|\le\av{2\num+1}_\psi$.

\begin{lemma}[small excess means almost matched]\label{matched}
Let $Z=Q-2\kappa\num$. There is $C$ with the following property. If $\omega\le\eps_1\le\frac1{100}$, then $\norm{Z\psi}\le C\eps_1^{1/4}\norm{(\num+1)\psi}$ for all $\psi$ in the domain of $\num$, and $|\av Z_\psi|\le C\eps_1^{1/4}\av{\num+1}_\psi$ for all $\psi\in\Sp$. Also $q_*w^2\av{y_*}_\eta^2\le C(\sqrt{\eps_1}+w)w$ if $w\le\frac12$.
\end{lemma}
\begin{proof}
By \eqref{conv}
\[G(d)-G(v)-G'(v)(d-v)=\int_v^d(d-u)G''(u)\,du\ge\frac dv-1-\ln\frac dv .\]
The left side is at most $\eps_1$, so $|d/v-1|\le C\sqrt{\eps_1}$. Since $q_*v=|\Gh'(\ln v)|\le1$, $\chi=|\Gh'(\ln d)|$ and $0\le\Gh''\le1$,
\[|q_*d-\chi|\le q_*v\Bigl|\frac dv-1\Bigr|+|\Gh'(\ln v)-\Gh'(\ln d)|\le C\sqrt{\eps_1}.\]
With $\rho_*=q_*d_a$ we get $|\rho_*-\chi|\le C\sqrt{\eps_1}$, because $q_*(d_a-d)\le\eps_1$.

Write $y_*=\sqrt{2d_a}\,X_{\alpha_*}$ and $y_0=\sqrt{2d}\,X_{\pi/2}$. Then $Z=2\rho_*X_{\alpha_*}^2-2\chi P^2-(\rho_*-\chi)$. Let $c_*=|\cos\alpha_*|$. The operator $X_{\alpha_*}^2-P^2$ is a combination of $X^2$, $P^2$ and $XP+PX$ with coefficients of modulus at most $c_*$. By \eqref{quad}, $\norm{Z\psi}\le C(|\rho_*-\chi|+\rho_*c_*)\norm{(\num+1)\psi}$, and in the same way for the forms. It remains to bound $\rho_*c_*$.
\begin{itemize}
\item \emph{Upper sign}, $y_*=\sqrt s\bigl[(a-\frac1a)\cos\frac\beta2\,X+(a+\frac1a)\sin\frac\beta2\,P\bigr]$. Then $d_a-d=\frac12s(a-\frac1a)^2$ and $c_*^2=s(a-\frac1a)^2\cos^2\frac\beta2/(2d_a)\le(d_a-d)/d_a$. So $\rho_*c_*^2\le q_*(d_a-d)\le\eps_1$ and $\rho_*c_*\le\sqrt{\rho_*\eps_1}\le C\sqrt{\eps_1}$.
\item \emph{Lower sign}, $y_*=\sqrt s\bigl[(a+\frac1a)\cos\frac\beta2\,X+(a-\frac1a)\sin\frac\beta2\,P\bigr]$. Then $d_a-d=\frac12s(a-\frac1a)^2+2s\chi$. If $\chi\ge\sqrt{\eps_1}$, then
\[\rho_*c_*^2=\tfrac12q_*s\bigl(a+\tfrac1a\bigr)^2\cos^2\tfrac\beta2\le q_*\bigl[\tfrac12s\bigl(a-\tfrac1a\bigr)^2+2s\bigr]\le\Bigl(1+\frac1\chi\Bigr)q_*(d_a-d)\le\frac{2\eps_1}\chi\le2\sqrt{\eps_1},\]
and $\rho_*c_*\le C\eps_1^{1/4}$. If $\chi<\sqrt{\eps_1}$, then $\rho_*\le C\sqrt{\eps_1}$ and $c_*\le1$.
\end{itemize}

\emph{Last claim.} Let $q_*>0$, so $v=\delta(\vf)=\Var_\vf y_*$. With $Y=\av{y_*^2}_\eta$, \eqref{split} gives
\begin{equation}\label{vlower}
v\ge(1-w)d_a+wY-w^2Y=(1-w)(d_a+wY).
\end{equation}
As $v\le(1+C\sqrt{\eps_1})d$ and $d_a\ge d$, we get $wY\le C(\sqrt{\eps_1}+w)d$. So $q_*w^2\av{y_*}_\eta^2\le w\cdot q_*\cdot wY\le C(\sqrt{\eps_1}+w)w$, since $q_*d\le C$.
\end{proof}

\section{High levels cost much less than the budget}\label{sec:high}

The right side of \eqref{budget} is the budget for the relative entropies. For a vector $\eta\in\Sp$, or a multiple of such a vector, let $k_j=\eta/g$ in the representation of $X_j$, where $g=\vac$ is the real function $\pi^{-1/4}e^{-t^2/2}$. Then $|k_j|^2$ is the density of the law of $X_j$ relative to $\gamma$ if $\norm\eta=1$. For $0<w\le1$ put
\[S_j(\eta;w)=\int|k_j|^2\lnp\bigl(w|k_j|^2\bigr)\,d\gamma .\]

\begin{lemma}\label{crude}
Let \eqref{budget} hold for some $\omega\ge0$. For all $\eta\in\Sp$ and $0<w\le1$ we have $S_1(\eta;w)+S_2(\eta;w)\le\av Q_\eta+\omega+2\ln2$.
\end{lemma}

\begin{lemma}\label{high}
There are universal $\tau_0,c_0\in(0,1)$ with the following property. Let \eqref{budget} hold with $\omega\le1$, and let $\norm{(Q-2\kappa\num)\psi}\le\tau_0\norm{(\num+1)\psi}$ for all $\psi$ in the domain of $\num$ and $|\av{Q-2\kappa\num}_\psi|\le\tau_0\av{\num+1}_\psi$ for all $\psi\in\Sp$. Then for every $\eta\in\Sp$ with only levels $n\ge M\ge1$, and $0<w\le1$,
\[S_1(\eta;w)+S_2(\eta;w)\le\av Q_\eta-c_0\min\bigl(M,\ln\tfrac1w\bigr)+3 .\]
\end{lemma}

\begin{proof}[Proof of both lemmas]
Fix $\eta$ and the functions $V_j=\lnp(w|k_j|^2)$ of $X_j$, so that $S_j=\av{V_j}_\eta$. Let $\LL_j=\{V_j>0\}$ and $\Lambda=\ln(1/w)$. By the variational formula for the relative entropy, for every unit vector $\psi\in\Sp$ and every function $U_j\ge0$ bounded above by $t^2+\text{const}$
\[\sum_j\av{U_j(X_j)}_\psi\le\sum_jR_j(\psi)+\sum_j\ln\int e^{U_j}d\gamma .\]
$\eta$ is a bounded function in each representation, so $V_j\le X_j^2+C_\eta$. First take $U_j=V_j$: then $\int e^{V_j}d\gamma=\int\max(1,w|k_j|^2)\,d\gamma\le2$. Then take $U_j=V_j+\Lambda1_{\LL_j}$: then $\int e^{U_j}d\gamma\le1+w^{-1}\int_{\LL_j}w|k_j|^2d\gamma\le2$. Define the quadratic form
\[T(\psi)=\ip\psi{(Q-V_1-V_2)\psi}+(\omega+2\ln2)\norm\psi^2\]
for all vectors $\psi$ with finite second moments, unit or not. With \eqref{budget} we get $T(\psi)\ge0$ and $T(\psi)\ge\Lambda\sum_j\av{1_{\LL_j}}_\psi$ for all unit $\psi\in\Sp$. By homogeneity $T(\psi)\ge0$ for all vectors with finite second moments. The first statement at $\psi=\eta$ is Lemma \ref{crude}.

For Lemma \ref{high} let $\tau_0=\frac1{100}$, $\mu_j=\av{1_{\LL_j}}_\eta$ and $\mu_0=\frac1{400}$.

\emph{Case $\mu_1+\mu_2>\mu_0$.} Then $T(\eta)\ge\mu_0\Lambda$.

\emph{Case $\mu_1+\mu_2\le\mu_0$.} $T$ is a positive semidefinite Hermitian form on the space of vectors with finite second moments. We use the Cauchy--Schwarz inequality $|T(\eta,\xi)|^2\le T(\eta)T(\xi)$ with
\[\xi=\num^{-1}\eta,\]
which lies in the domain of $\num$. Note that $\norm\xi\le1$.
\begin{itemize}
\item \emph{$T(\xi)$ is small.} As $V_j\ge0$ and $\omega+2\ln2\le3$,
\[T(\xi)\le2\kappa\ip\xi{\num\xi}+\tau_0\ip\xi{(\num+1)\xi}+3\norm\xi^2\le9\ip\eta{\num^{-1}\eta}\le\frac9M .\]
\item \emph{$T(\eta,\xi)$ is not small.} $\ip\eta{2\kappa\num\xi}=2\kappa\ge2$, and $|\ip\eta{(Q-2\kappa\num)\xi}|\le\tau_0\norm{(\num+1)\num^{-1}\eta}\le2\tau_0$. The constant term is $\ge0$. In the representation of $X_j$ we have $V_j=\lnp(\sqrt\pi\,w|\eta|^2e^{t^2})\le t^2+\lnp|\eta|^2+1$. On $\LL_j$, which has mass $\mu_j$ under $|\eta|^2$,
\begin{align*}
|\ip\eta{V_j\xi}|&\le\sqrt{\mu_j}\bigl(\norm{X_j^2\xi}+\norm\xi\bigr)+\norm\xi_\infty\int_{\LL_j}|\eta|\lnp|\eta|^2\,dt\\
&\le\sqrt{\mu_j}(4+1)+2\mu_j\le7\sqrt{\mu_j}.
\end{align*}
Here $\norm{X_j^2\xi}\le2\norm{(\num+1)\num^{-1}\eta}\le4$ by \eqref{quad}; $t\lnp t^2\le t^2$ for $t\ge0$; and $\norm\xi_\infty^2\le\norm\xi\norm{\xi'}\le\ip\xi{(2\num+1)\xi}^{1/2}\le\sqrt3$, where $\xi'$ is the derivative in the representation of $X_j$, that is, up to a factor $i$, the conjugate quadrature applied to $\xi$. Hence
\[\Rea T(\eta,\xi)\ge2-0.02-7(\sqrt{\mu_1}+\sqrt{\mu_2})\ge2-0.02-0.7>1 .\]
\end{itemize}
So $T(\eta)\ge M/9$.

In both cases $S_1+S_2=\av Q_\eta+\omega+2\ln2-T(\eta)\le\av Q_\eta+3-\min(M/9,\Lambda/400)$. This is the claim with $c_0=\frac1{400}$.
\end{proof}

\begin{remark}
For a distant small bump, that is a coherent state far away with weight $w$, \eqref{budget} is nearly an equality for the bump alone, whatever its energy. Lemma \ref{high} finds the gain $\ln(1/w)$ there. The vector $\xi=\num^{-1}\eta$ makes the estimate independent of how the energy of $\eta$ is spread over the levels.
\end{remark}

\section{The local bound}\label{sec:local}

Let $f_j=\vf/g$ in the representation of $X_j$. Since $\int|f_j|^2d\gamma=1$,
\[R_j(\vf)=\int\EE(|f_j|)\,d\gamma,\qquad\EE(t)=t^2\ln t^2-t^2+1\ge0 .\]

\begin{lemma}\label{pointwise}
For complex $z,z_1,z_2$ and $0<\theta\le\frac14$:
\begin{itemize}
\item[\rm(a)] $\EE(|1+z|)\le C|z|^2+|z|^2\lnp|z|^2$.
\item[\rm(b)] If $|z_1|\le\theta$, then $\EE(|1+z_1+z_2|)\le2(\Rea z_1)^2+C\theta|z_1|^2+C_\theta|z_2|^2+|z_2|^2\lnp|z_2|^2$.
\item[\rm(c)] If $|z_1|>\theta$, then $\EE(|1+z_1+z_2|)\le C_\theta|z_1|^5+C|z_2|^2+|z_2|^2\lnp|z_2|^2$.
\end{itemize}
\end{lemma}
\begin{proof}
We have $\EE(1)=\EE'(1)=0$ and $\EE''(1)=4$.

(a) For $|z|\le\frac12$ use Taylor's formula and $\bigl||1+z|-1\bigr|\le|z|$. Let $r=|z|>\frac12$. If $|1+z|\le1$, then $\EE\le1$. Otherwise $\EE\le(1+r)^2\ln(1+r)^2\le r^2\lnp r^2+Cr^2$.

(b) Let $z=z_1+z_2$. If $|z_2|\le\theta$, then $|z|\le2\theta\le\frac12$ and $|1+z|-1=\Rea z+O(|z|^2)$, so $\EE\le2(\Rea z)^2+C|z|^3\le2(\Rea z)^2+2C\theta|z|^2$. Now use $(\Rea z)^2\le(1+\theta)(\Rea z_1)^2+(1+1/\theta)|z_2|^2$ and $|z|^2\le2|z_1|^2+2|z_2|^2$. If $r=|z_2|>\theta$, use (a) with $|z|\le r+\theta\le2r$ and $(r+\theta)^2\lnp(r+\theta)^2\le r^2\lnp r^2+Cr^2$; here the left side vanishes unless $r\ge\frac34$.

(c) Let $b=|z_1|>\theta$ and $r=|z_2|$. If $r\le\max(b^2,1)$, then $|z|\le C_\theta\max(b,b^2)$, and (a) gives $\EE\le C_\theta b^5$. If $r>\max(b^2,1)$, then $|z|\le r+\sqrt r$ and $(r+\sqrt r)^2\ln(r+\sqrt r)^2\le r^2\ln r^2+Cr^2$; use (a).
\end{proof}

Let $w\le\frac14$ and $s_0=1-\sqrt{1-w}\in[0,w]$. Then $f_j=1-s_0+\sqrt w\,k_j$ with $k_j=\eta/g$, $\int|k_j|^2d\gamma=1$ and $\int k_j\,d\gamma=\ip0\eta=0$.

\subsection{The case \texorpdfstring{$\omega>\eps_1$}{of large excess}}\label{large}
Here $\eps_1\in(0,\frac1{100}]$ is any fixed number. Apply Lemma \ref{pointwise}(a) to $z=\sqrt w\,k_j-s_0$. With $r=\sqrt w|k_j|$ we have $(r+w)^2\lnp(r+w)^2\le r^2\lnp r^2+Cr^2$, because the left side vanishes unless $r\ge\frac34$. So $R_j(\vf)\le Cw+wS_j(\eta;w)$. By Lemma \ref{crude}, $R_1(\vf)+R_2(\vf)\le w(\av Q_\eta+\omega+C)$. If $q_*>0$, then $v=\delta(\vf)\ge w(1-w)\av{y_*^2}_\eta$ by \eqref{vlower}, and $q_*v\le1$. So $q_*w^2\av{y_*}_\eta^2\le w/(1-w)\le2w$. By \eqref{identity}
\begin{equation}\label{largebound}
m(\vf)\ge(1-w)\omega-Cw .
\end{equation}
This exceeds $\eps_1/2$ and $4w$ as soon as $w\le c\eps_1$ with a universal $c>0$.

\subsection{The case \texorpdfstring{$\omega\le\eps_1$}{of small excess}}\label{small}
Let $\varrho\in(0,1]$. Choose in this order: $\theta$ small; $B_\theta=C_\theta+10$ with the constant $C_\theta$ of \eqref{sum} below; $M$ with $c_0(M+1)\ge B_\theta+3$; $\eps_1$ small; $w_0$ small, in particular $w_0\le\min(\frac14,e^{-(M+1)})$. For $\eps_1$ small, Lemma \ref{matched} gives the hypotheses of Lemma \ref{high}, and $\tau:=C\eps_1^{1/4}$ is as small as we like. Let $w\le w_0$.

Split $\eta=\eta_1+\eta_2$, where $\eta_1$ is the part in the levels $3\le n\le M$ and $\eta_2$ the part in the levels $n>M$. Let $\nu=\norm{\eta_2}^2$, $\eta_1=\sum_nc_n|n\rangle$ and $k_j=k_{1,j}+k_{2,j}$ accordingly.

\emph{High part.} For $\nu>0$ we have $S_j(\eta_2;w)=\nu S_j(\eta_2/\sqrt\nu;w\nu)$. Lemma \ref{high} with $w\nu$ in place of $w$ and $M+1$ in place of $M$, and $\ln(1/(w\nu))\ge\ln(1/w)\ge M+1$, give
\begin{equation}\label{highpart}
S_1(\eta_2;w)+S_2(\eta_2;w)\le\ip{\eta_2}{Q\eta_2}-B_\theta\nu .
\end{equation}
For $\nu=0$ this is trivial.

\emph{Low part.} In the representation of $X_j$, $|n\rangle/g$ is, up to sign, $e^{\mp in\beta/2}$ times a real polynomial of degree $n$, and these polynomials are orthonormal in $L^2(\gamma)$. So
\begin{equation}\label{lowpart}
\begin{aligned}
2\sum_j\int(\Rea k_{1,j})^2d\gamma&=2\sum_n\Bigl[\bigl(\Rea(c_ne^{-in\beta/2})\bigr)^2+\bigl(\Rea(c_ne^{in\beta/2})\bigr)^2\Bigr]\\
&\le2\sum_n\bigl(1+|\cos n\beta|\bigr)|c_n|^2 .
\end{aligned}
\end{equation}
Indeed the bracket is $|c_n|^2+|c_n|^2\cos(n\beta)\cos(2\arg c_n)$.

\emph{Sum.} Apply Lemma \ref{pointwise}(b), (c) with $z_1=\sqrt w\,k_{1,j}-s_0$ and $z_2=\sqrt w\,k_{2,j}$. As $\int k_{1,j}d\gamma=0$, we have $\int(\Rea z_1)^2d\gamma\le w\int(\Rea k_{1,j})^2d\gamma+w^2$. Also $\int|z_1|^2d\gamma\le2w$, and $\int|z_1|^5d\gamma\le C_Mw^{5/2}$ because $k_{1,j}$ is a polynomial of degree at most $M$ with norm at most $1$ in $L^2(\gamma)$. Hence
\begin{equation}\label{sum}
\begin{aligned}
R_1(\vf)+R_2(\vf)\le w\Bigl[&\sum_n2\bigl(1+|\cos n\beta|\bigr)|c_n|^2+C\theta+C_\theta\nu\\
&+S_1(\eta_2;w)+S_2(\eta_2;w)+C_{\theta,M}\sqrt w\Bigr].
\end{aligned}
\end{equation}

\emph{Conclusion.} $Q$ differs from the diagonal operator $2\kappa\num$ by $Z$, and $\eta_1$ has finitely many levels, so it lies in the domain of $\num$. By Lemma \ref{matched}, $|\ip{\eta_1}{Z\eta_1}|\le\tau(M+1)$ and $|\ip{\eta_2}{Z\eta_1}|\le\tau(M+1)$. So
\[\av Q_\eta\ge\sum_n2\kappa n|c_n|^2-C\tau(M+1)+\ip{\eta_2}{Q\eta_2}.\]
Insert this, \eqref{highpart}, \eqref{sum} and the last claim of Lemma \ref{matched} in \eqref{identity}:
\[m(\vf)\ge\omega+w\Bigl[\sum_n\bigl(2\kappa n-2(1+|\cos n\beta|)\bigr)|c_n|^2+10\nu-C\theta-C\tau(M+2)-C_{\theta,M}\sqrt w\Bigr].\]

\emph{The gap.} For $n\ge3$ and $0<\beta\le\frac\pi2$
\begin{equation}\label{gap}
2(1+\cos\beta)n-2\bigl(1+|\cos n\beta|\bigr)\ge4 .
\end{equation}
For $n\ge4$ the left side is at least $2n-4\ge4$. For $n=3$ it is $4+6\chi-2|\cos3\beta|$, and $|\cos3\beta|=\chi|4\chi^2-3|\le3\chi$.

As $\sum_n|c_n|^2=1-\nu$, the square bracket is at least $4-C\theta-C\tau(M+2)-C_{\theta,M}\sqrt w$. With the choices above
\begin{equation}\label{smallbound}
m(\vf)\ge(4-\varrho)w+\omega .
\end{equation}

\begin{proof}[Proof of Theorem \ref{local}, lower bound]
If $D(\psi)=0$, use $m\ge0$. For $\varrho>1$ use the result for $\varrho=1$. For $\varrho\le1$ and $0<w=D(\psi)\le w_0(\varrho)$, with $w_0(\varrho)$ also below $c\eps_1$ of Section \ref{large}, the claim is \eqref{largebound} if $\omega>\eps_1$ and \eqref{smallbound} if $\omega\le\eps_1$. No constant depends on $\beta$, that is on $d$.
\end{proof}

\subsection{The number 4 is optimal}\label{optimal}
Fix $\beta\in(0,\frac\pi2)$, so that $d<\frac12$, and let $\vf=\sqrt{1-w}\,\vac+\sqrt w\,e^{i\alpha}|3\rangle$ with $\alpha$ such that \eqref{lowpart} is an equality. Take the matched tangent $v=d$, $y=y_0$ in \eqref{tangent}. For it $Q=2\kappa\num$ and $\omega=0$, and $\av{y_0}_\vf=0$. So $m(\vf)\le6\kappa w-R_1(\vf)-R_2(\vf)$. Here $f_j=1+\sqrt w\,k_j+O(w)$ with a polynomial $k_j$. By $\EE''(1)=4$ and dominated convergence, with the bound of Lemma \ref{pointwise}(a), $R_j(\vf)=2w\int(\Rea k_j)^2d\gamma+o(w)$. So
\[m(\vf)\le w\bigl(4+6\chi-2|\cos3\beta|\bigr)+o(w).\]

\emph{$D(\vf)=w$ for small $w$.} The choice $g=\vac$ gives $D(\vf)\le w$. Let $g'\in\GG$ and $\zeta^2=1-|\ip0{g'}|^2$.

First let $\zeta\le\frac12$. A pure Gaussian state is annihilated by $a-z_2a^\dagger-z_1$ with some $z_1,z_2\in\mathbb C$, $|z_2|<1$, where $a=(X+iP)/\sqrt2$. For $b_n=\ip n{g'}$ this gives $b_1=z_1b_0$, $\sqrt2\,b_2=z_2b_0+z_1b_1$ and $\sqrt3\,b_3=\sqrt2\,z_2b_1+z_1b_2$. As $|b_0|\ge\frac12$ and $|b_1|,|b_2|\le\zeta$, the first two equations give $|z_1|,|z_2|\le C\zeta$, and the third gives $|b_3|\le C\zeta^2$. So
\[|\ip{g'}\vf|^2\le(1-w)(1-\zeta^2)+2\sqrt w\,C\zeta^2+C^2w\zeta^4\le1-w\quad\text{for small }w .\]
If $\zeta>\frac12$, then $|\ip{g'}\vf|^2\le(\sqrt{3/4}+\sqrt w)^2<1-w$ for small $w$.

\emph{Limits.} $\delta(\vf)\to d<\frac12$ as $w\to0$. Let first $w\to0$ and then $\beta\to\frac\pi2$, that is $\chi\to0$ and $|\cos3\beta|\to0$. So for every number $c'>4$ there are states with $\delta<\frac12$, arbitrarily small $D$ and $m<c'D$. This completes the proof of Theorem \ref{local}, and with Section \ref{sec:global} that of Theorem \ref{global}.\hfill\qedsymbol

\section{The case without covariance term}\label{sec:nocov}

\begin{proof}[Proof of Corollary \ref{nocov}]
Use the constants $w_0=w_0(1)$ and $\eps_1$ that belong to $\varrho=1$. We have $m_0\ge m$. So $m_0\ge3w_0\ge3w_0D_0$ if $D(\psi)\ge w_0$, by Section \ref{sec:global}. Let $w=D(\psi)<w_0$ and let $g$ be the best Gaussian state in $\GG$, with $d$ and $s$ as in Section \ref{sec:frame}.

The changes of $\psi$ in the normal form of Section \ref{sec:frame} also preserve $m_0$ and $D_0$, as they preserve the condition $\sigma_{xp}=0$. Let $w>0$. Repeat Sections \ref{sec:frame} to \ref{sec:local} for $\vf=\psi$ with $v=\frac12$, $q_*=0$ and $y_*=y_0$. Then $\Phi_*-I_v=m_0$ and $\omega=G(d)$. \eqref{budget} and \eqref{identity} hold, the latter with $m_0$ in place of $m$. Lemma \ref{matched} holds too: its proof uses the relation between $v$ and $\delta(\vf)$ only for the last claim, which is trivial for $q_*=0$. So \eqref{smallbound} gives $m_0\ge3w+G(d)$ if $G(d)\le\eps_1$, and \eqref{largebound} gives $m_0\ge\eps_1/2$ otherwise. In the second case we are done, as $D_0\le1$. For $w=0$ we have $\psi=g$ up to a phase and $m_0=G(d)$, so the first bound holds as well.

In the first case compare $g$, which has the form $\exp(-(b+ic)x^2/2)$ up to normalisation and a displacement, with $g_0$ of the form $\exp(-bx^2/2)$, with the same means. We have $|\ip{g_0}g|^2=(1+c^2/(4b^2))^{-1/2}$ and $G(d)=\ln2s=\frac12\ln(1+c^2/b^2)$. So
\[1-|\ip{g_0}g|^2\le\tfrac12\ln\Bigl(1+\frac{c^2}{4b^2}\Bigr)\le G(d).\]
As $(1-|\ip\cdot\cdot|^2)^{1/2}$ is a metric on rays, $D_0(\psi)\le(\sqrt w+\sqrt{G(d)})^2\le2w+2G(d)\le2m_0$.
\end{proof}

\section{Numerical checks}\label{sec:num}

We compared the statements with examples in floating point. No proof uses these computations, and no number in this section is certified.
\begin{itemize}
\item \emph{Upper bounds on the best constant.} A state with $\delta=1.667$ has $m=0.5038$, $D=0.502$ and $m/D=1.003$. A state with $\delta=0.402$ has $m=1.2196$, $D=0.4703$ and $m/D=2.593$, the lowest value we found for $\delta<\frac12$. So the best constant in Theorem \ref{global} is at most about $1.01$ over all $\delta$, and at most about $2.6$ for $\delta<\frac12$. Both values presuppose that the numerical search found the best Gaussian state; if it missed it, the true $D$ is smaller and the true ratio larger. $D$ is found by a grid over all four parameters of the Gaussian state and local searches from the best $20$ grid points. The two states come from separate numerical searches, which the program does not repeat and which do not give reliable minima.
\item \emph{The local constant.} For $\sqrt{1-w}\,\vac+\sqrt w\,e^{i\alpha}|3\rangle$ with the best phase and $w=10^{-4}$, $m/w=3.997$, $4.382$, $8.500$, $8.016$ at $\beta=\frac\pi2$, $1.2$, $0.6$, $0.05$. The limits $4+6\cos\beta-2|\cos3\beta|$ for $w\to0$ are $4.000$, $4.381$, $8.498$, $8.015$.
\item Inequality \eqref{budget} with random mismatched $v$ and $y_*$, $1500$ cases: no violation, smallest slack $0.012$.
\item Lemma \ref{high} in the matched case, $1500$ random $\eta$: $T(\eta)\ge\Lambda(\mu_1+\mu_2)$ holds with smallest slack $1.78$, and $T(\eta)\ge\min(M/9,\Lambda/400)$ holds by a factor of about $50$.
\item The minimum in \eqref{gap} over $3\le n\le40$ is $4$, and \eqref{conv} holds on a grid.
\item The overlap formula of Section \ref{sec:frame} was confirmed for $200$ random Gaussian states.
\item The smallest $m_0/D_0$ over $150$ random states is $1.20$. Here $D_0$ is found by five local searches only; if they missed the best Gaussian state, the true ratio is larger.
\end{itemize}

\section{Open questions}
\begin{enumerate}
\item What is the best constant $C$ in Theorem \ref{global}, over all $\delta$ and for $\delta<\frac12$? Is there a proof with an explicit constant of reasonable size?
\item Is there a similar bound for mixed states, with the distance to pure Gaussian states or to mixtures of them, for $n$ modes, or for states with infinite second moments?
\item Is there stability for the stronger inequality of \cite{comp}, with the entropy power of $y$ in place of $\Var y$?
\end{enumerate}

\appendix
\section{Proofs of the three facts}\label{app}

We prove (M), (K) and (B) of Section \ref{setting} for one mode and pure states, following \cite{comp}. Let $Y=c\cdot R$ be a quadrature, $c\in\R^2\setminus\{0\}$, and $\vf\in\Sp$. In the representation of $Y$ the state is a function $\vf(y)$ in $H^1(\R)$, and $r=|\vf|^2$ is the density of $Y$. Let $I_Y=\int r'^2/r$ be its Fisher information. We have $W\Gamma^{-1}W\tp=\Gamma/\det\Gamma$, so $c\tp W\Gamma^{-1}W\tp c=\Var Y/\det\Gamma$.

\begin{lemma}\label{fisher}
$I_Y\le4\det\Gamma/\Var Y$. In particular $I_Y\le C_c\tr\Gamma$.
\end{lemma}
\begin{proof}
Take $u\in\R^2$ with $c\cdot Wu=1$ and let $A=u\cdot R-\av{u\cdot R}$. Differentiate the density of $Y$ along the displacement $e^{itA}$ at $t=0$: up to a sign, $r'=2\Ima(\bar\vf A\vf)$. So $r'^2\le4r|A\vf|^2$ and $I_Y\le4u\tp\Gamma u$. The minimum of $u\tp\Gamma u$ under $c\cdot Wu=1$ is $(c\tp W\Gamma^{-1}W\tp c)^{-1}=\det\Gamma/\Var Y$. For the last claim take a fixed $u$.
\end{proof}

\subsection*{Entropies are finite and continuous}
We have $r\le\norm\vf\norm{\vf'}$, which is bounded by the second moments. So $r\ln r$ is integrable over $\{r>1\}$. Over $\{r<1\}$ use $-t\ln t\le t|y|+e^{-|y|-1}$ for $0<t<1$ and the second moment. Hence $h(Y)$ is finite. Now let $\vf_k\to\vf$ in $L^2$, all unit vectors, with bounded second moments. The densities converge in $L^1$, are uniformly bounded and have bounded second moments. By the two bounds just given the functions $r_k\ln r_k$ are uniformly integrable and tight. So $h(Y)(\vf_k)\to h(Y)(\vf)$.

\subsection*{Proof of (K)}
Stam's inequality in one dimension is $e^{2h(Y)}I_Y\ge2\pi e$. With Lemma \ref{fisher}, $h(x)+h(p)\ge-C-C\ln(1+\tr\Gamma)$, while $\tr\Xi\Gamma\ge c_\Xi\tr\Gamma$ with $c_\Xi>0$. So $F$ is bounded below, and a bound on $F$ from above bounds $\tr\Gamma$. For centred states this bounds $\norm{x\vf}$ and $\norm{p\vf}$. By Rellich's theorem a subsequence converges in $L^2$ to a unit vector $\vf$, and $x\vf_k$, $p\vf_k$ converge weakly to $x\vf$, $p\vf$. So $\vf\in\Sp$, and $\vf$ is centred. The entropies converge by the previous paragraph, and $\tr\Xi\Gamma$ is a sum of two terms $\norm{(u\cdot R)\vf}^2$, which are weakly lower semicontinuous.\hfill\qedsymbol

\subsection*{Proof of (M)}
Displacement operators map the vectors with finite second moments to themselves, so $\vf_\pm\in\Sp$; and $K_\pm\vf\to\vf/\sqrt2$, so $\vf_\pm\to\vf$. Averaged over the outcomes, the state becomes
\begin{equation}\label{avg}
\sum_\pm K_\pm|\vf\rangle\langle\vf|K_\pm=\frac12\sum_\pm e^{\pm i\eps A}|\vf\rangle\langle\vf|e^{\mp i\eps A},
\end{equation}
a random displacement, which shifts $R$ by $\pm\eps Wv$ and $Y$ by $\pm\eps\ell$ with $\ell=c\cdot Wv$. Let $\mu$ be defined by $\mu r=\Rea(\bar\vf A\vf)$; then $\mu\in L^2(r)$. For $|t|\le1$ let
\[L(t)=\tfrac12(1+t)\ln(1+t)+\tfrac12(1-t)\ln(1-t),\qquad\text{so that }\ \tfrac12t^2\le L(t)\le\tfrac12t^2+t^4 .\]
The entropy of a law with the two probabilities $\frac12(1\pm t)$ is $\ln2-L(t)$.

\begin{lemma}\label{balance}
$\displaystyle\limsup_{\eps\to0}\eps^{-2}\Bigl[\sum_\pm p_\pm h(Y)(\vf_\pm)-h(Y)(\vf)\Bigr]\le\tfrac12\ell^2I_Y-2\Var_r(\mu)$.
\end{lemma}
\begin{proof}
Let $r_\pm=r(\cdot\pm\eps\ell)$ and $\bar r=(r_++r_-)/2$, the density of $Y$ in the averaged state \eqref{avg}. So $\sum_\pm p_\pm h(Y)(\vf_\pm)=h(\bar r)-J$, where $J\ge0$ is the mutual information of $Y$ and the outcome, and the bracket is $[h(\bar r)-h(r)]-J$.

\emph{Gain.} Since $h(r_\pm)=h(r)$, we have $h(\bar r)-h(r)=\int\bar rL(t)$ with $t=(r_+-r_-)/(2\bar r)$. Let $f=r^{1/2}$ and $f_\pm=r_\pm^{1/2}$. Then $4\norm{f'}^2=I_Y$ and
\[\bar r^2t^2=\tfrac14(f_+-f_-)^2(f_++f_-)^2\le(f_+-f_-)^2\bar r .\]
Hence $\int\frac12\bar rt^2\le\frac12\norm{f_+-f_-}^2\le\frac12(2\eps\ell)^2\norm{f'}^2=\frac12\eps^2\ell^2I_Y$. The remainder is at most $\int\bar rt^4\le\int t^2(f_+-f_-)^2$, and this is $o(\eps^2)$. Indeed $(f_+-f_-)/\eps\to2\ell f'$ in $L^2$ and $|t|\le1$; from every sequence $\eps\to0$ one can choose a subsequence along which $t\to0$ almost everywhere on $\{f>0\}$; and $f'=0$ almost everywhere on $\{f=0\}$.

\emph{Loss.} Let $2\eps d_\eps=|K_+\vf|^2-|K_-\vf|^2=2\Rea\bigl(\overline{\cos(\eps A)\vf}\,\sin(\eps A)\vf\bigr)$. As $\sin(\eps A)\vf/\eps\to A\vf$ in $L^2$, we have $d_\eps\to\mu r$ in $L^1$ and $\Delta:=p_+-p_-=2\eps\av A+o(\eps)$. The mutual information is $J=\int\bar rL(2\eps d_\eps/\bar r)-L(\Delta)$, so
\[J\ge2\eps^2\int\frac{d_\eps^2}{\bar r}-2\eps^2\av A^2-o(\eps^2).\]
The functional $(d,r)\mapsto\int d^2/r$ is convex and lower semicontinuous in $L^1$. So $\liminf J/\eps^2\ge2\int\mu^2r-2\av A^2=2\Var_r(\mu)$.
\end{proof}

\emph{Sum over $v$, entropies.} Let $v$ run through the two columns of $\Gamma^{-1/2}$, so that $\sum_vvv\tp=\Gamma^{-1}$. Then $\sum_v\ell^2=c\tp W\Gamma^{-1}W\tp c=\Var Y/\det\Gamma$. The variance of $\mu=\mu_v$ is at least that of its best linear approximation by $Y$, which is $\Cov(Y,v\cdot R)^2/\Var Y$, and $\sum_v\Cov(Y,v\cdot R)^2=\sum_v(c\tp\Gamma v)^2=\Var Y$. So by Lemmas \ref{balance} and \ref{fisher} the sum over $v$ of the left sides in Lemma \ref{balance} is at most
\[\frac{I_Y\Var Y}{2\det\Gamma}-2\le0 .\]
We use this for $Y=x$ and $Y=p$.

\emph{Sum over $v$, second moments.} Let $\tilde R=R-\av R_\vf$. By \eqref{avg} the averaged second moments of $\tilde R$ grow by exactly $\eps^2(Wv)(Wv)\tp$, and the averaged mean stays $0$. Moreover
\[p_+\av{\tilde R}_{\vf_+}-p_-\av{\tilde R}_{\vf_-}=\av{\cos(\eps A)\tilde R\sin(\eps A)+\sin(\eps A)\tilde R\cos(\eps A)}_\vf=2\eps\Gamma v+o(\eps).\]
Next we use that $\sin(\eps A)\vf/\eps\to A\vf$ and $\tilde R\cos(\eps A)\vf\to\tilde R\vf$ in $L^2$; the second holds because $\cos(\eps A)$ is a mean of two displacements. As $p_\pm\to\frac12$, $\av{\tilde R}_{\vf_\pm}=\pm2\eps\Gamma v+o(\eps)$. Subtract the squares of the means, $4\eps^2\Gamma vv\tp\Gamma+o(\eps^2)$ on average, and sum over $v$:
\[\sum_v\sum_\pm p_\pm\bigl(\Gamma(\vf_\pm)-\Gamma(\vf)\bigr)=\eps^2\bigl(W\Gamma^{-1}W\tp-4\Gamma\bigr)+o(\eps^2).\]

Together this gives the first inequality in \eqref{weakm}. For the second one, $4\Gamma-W\Gamma^{-1}W\tp=(4-1/\det\Gamma)\,\Gamma\ge0$. As $\Xi>0$ and $\Gamma>0$, the trace vanishes only if $\det\Gamma=\frac14$, and then $\vf$ is a pure Gaussian state.\hfill\qedsymbol

\subsection*{Proof of (B)}
Let $g$ be a pure Gaussian state, $s=\sigma_x\sigma_p$ and $d=\delta(g)=s-|\sigma_{xp}|$. From $d(s+|\sigma_{xp}|)=\det\Gamma=\frac14$ we get $2s=d+1/(4d)$ and $d\le\frac12$, so
\begin{equation}\label{gauss}
h(x)+h(p)=\ln(2\pi es)=\ln(\pi e)+G(d).
\end{equation}
Let $v\in(0,\frac12]$, $q=-G'(v)$, $y$, $\Phi=\Phi_{v,y}$ and $I_v$ be as in Section \ref{setting}. In $g$ we have $\Var y\ge d$, so $\Phi(g)\ge\ln(\pi e)+G(d)+qd\ge I_v$ by convexity of $G$.

For $\lambda>0$ let $F=\Phi+\lambda\tr\Gamma$. It is invariant under displacements. By (K) it has a minimiser $\vf$ on $\Sp$. Then $F(\vf_\pm)\ge F(\vf)$ for all $\vf_\pm$ of (M), and \eqref{weakm} shows that $\vf\in\GG$. So $F\ge F(\vf)\ge\Phi(\vf)\ge I_v$ on $\Sp$. Let $\lambda\to0$: $\Phi\ge I_v$ on $\Sp$. For a given $\psi\in\Sp$ choose $y$ optimal and $v=\min(\delta(\psi),\frac12)$. Then $\Phi(\psi)-I_v=m(\psi)$, as in \eqref{tangent}, and so $m(\psi)\ge0$.\hfill\qedsymbol

By \eqref{gauss}, $m=0$ on $\GG$. That there are no other equality cases is shown in \cite{comp}. For pure states it also follows from Theorem \ref{global}: $m(\psi)=0$ gives $D(\psi)=0$, and the supremum in $D$ is attained by Section \ref{sec:frame}.

\section*{Code}
The program for the numerical checks is at \url{https://github.com/ssenge/LAIF}, folder \path{laif/entropic-uncertainty-stability}. It needs numpy and scipy and takes a few seconds. The program uses an older numbering: its inequality (4), Lemma 3, Section 2, Section 4 and Corollary 3 are \eqref{budget}, Lemma \ref{high}, Section \ref{sec:frame}, Section \ref{sec:local} and Corollary \ref{nocov} here.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}